\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=28mm,top=25mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,65,93}
\usepackage[unicode,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Fields of limits for finite observations of Landen iterations},pdfauthor={Etsuo Kato},pdfkeywords={Landen transformation, elliptic integrals, semialgebraic observations, fields of limits, state dimension}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\title{\LARGE\bfseries Fields of limits for finite observations\\of Landen iterations}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}

We study the finite real limits obtainable from a fixed two-root Landen orbit. Observations use a bounded window of states, a finite list of formulas and real algebraic constants. For a root sequence that is not eventually periodic, every convergent semialgebraic observation has algebraic limit. For an eventually all-large word the rational limit field is generated over the real algebraic numbers $K$ by the limiting second coordinate. For a periodic tail containing a small step the generator is an exponential $W$ determined by the initial elliptic coordinates and the periodic phase. In both cases arithmetic and real square roots give the union of finite real square-root towers over the rational limit field, and semialgebraic observations give its relative algebraic closure in $\mathbb R$. We construct analytic parametrizations of entire finite windows and show that $\mathbb Q(W)$ is the smallest possible coefficient field for each phase and sign in the latter case. We also realize the periodic corrected outputs by an autonomous two-coordinate system tending to zero and prove minimality for transcendental limits from algebraic initial states.

\smallskip\noindent
\textbf{Keywords.} Landen transformation, elliptic integrals, semialgebraic observations, fields of limits, state dimension.

\noindent
\textbf{MSC 2020.} 33E05, 14P10, 11J81.

\end{abstract}
\section{Observations of a two-root iteration}\label{sec:1}

Write $K=\overline{\mathbb Q}\cap\mathbb R$. We use the iteration of Kato~\cite{Landen} on
\[
\mathcal D=\{(k,\nu):0<k<1,\ k^2<\nu<1\}.
\]
For a current pair compute
\begin{equation}\label{eq:1}
h=\frac{k^2}{(1+\sqrt{1-k^2})^2},\qquad
p=(1+h)^2\nu-2h,\qquad
A=\frac{p+\sqrt{p^2-4h^2}}2,\qquad C=\frac{h^2}{A}.
\end{equation}
The next pair is $(h,A)$ if $\epsilon_n=+1$ and $(h,C)$ if $\epsilon_n=-1$. These are called large and small steps, respectively. Both keep the orbit in $\mathcal D$, and $k_n\to0$ for every word~\cite[Lemma 2.2 and \S\,2]{Landen}. The initial pair may be any real point of $\mathcal D$.

\begin{definition}[Finite observations]\label{res:1.1}
A finite observation at time $n$ chooses one of a fixed finite family of scalar formulas applied to a window of states from $n-r_-$ through $n+r_+$, for fixed nonnegative integers $r_-,r_+$. Only sufficiently late evaluations need to be defined. No additional real state is carried between windows. The selection may depend arbitrarily on $n$. In all lower constructions a constant or a periodic selection on a tail suffices. A finite forward window can also be treated as a delayed observation.

We distinguish rational expressions over $K$, expressions over $K$ using arithmetic and the nonnegative square root of a nonnegative real number, and single-valued partial semialgebraic functions over $K$. For each class we collect the finite limits of observations converging along the full tail. Denote these sets by $\mathcal L_{\rm rat},\mathcal L_{\rm sq},\mathcal L_{\rm sa}$. For $F\subseteq\mathbb R$ a field, write $F^{(2)}$ for the union of its finite towers of real square-root adjunctions and $F^{\rm ra}$ for the elements of $\mathbb R$ algebraic over $F$.
\end{definition}

\subsection*{Elliptic coordinates}

To state the result let $\mathbf K(k)$ be the complete elliptic integral of the first kind with modulus $k$ and put
\[
M(k)=\frac{\pi}{2\mathbf K(k)},\;\;
L=M(k)\mathbf K(\sqrt{1-k^2}),\;\;
B=M(k)\int_0^{\sqrt{(1-\nu)/(\nu-k^2)}}
\frac{dx}{\sqrt{(1+x^2)(1+k^2x^2)}} .
\]
We call $t_n=\sqrt{(1-\nu_n)/(\nu_n-k_n^2)}$ the endpoint of the integral at step $n$. Then $0<B<L$. By~\cite[Lemma 2.2]{Landen},
\begin{equation}\label{eq:2}
L_{n+1}=2L_n,\qquad B_{n+1}=\epsilon_n B_n+(1-\epsilon_n)L_n .
\end{equation}
Elliptic integrals specify constants in the classification. They are not included among the observation operations.

\begin{theorem}[Classification]\label{res:1.2}
For every orbit the three limit sets are
\begin{equation}\label{eq:3}
\mathcal L_{\rm rat}=F,\qquad
\mathcal L_{\rm sq}=F^{(2)},\qquad
\mathcal L_{\rm sa}=F^{\rm ra},
\end{equation}
where the field $F$ is determined as follows.

\begin{enumerate}
\item If the word is not eventually periodic, $F=K$.
\item If all sufficiently late steps are large, let $\nu_*=\lim_n\nu_n$. Then $0<\nu_*<1$ and $F=K(\nu_*)$.
\item Otherwise, for an eventually periodic word, start numbering at the beginning of a periodic tail containing a small step. Let $\theta_n$ be the unique periodic solution of
\begin{equation}\label{eq:4}
\theta_{n+1}=(1-\epsilon_n+\epsilon_n\theta_n)/2 .
\end{equation}
These phases have a common odd reduced denominator $b$. With indices referring to the renumbered tail, put
\begin{equation}\label{eq:5}
D_0=B_0-\theta_0L_0,\qquad W=\exp(-2bD_0).
\end{equation}
Then $F=K(W)$.
\end{enumerate}
\end{theorem}

\begin{remark}[Dependence on the starting point]\label{res:1.3} In case 3, \eqref{eq:2} and \eqref{eq:4} give $D_{n+1}=\epsilon_n D_n$ for $D_n=B_n-\theta_nL_n$. Moving the origin along the tail either leaves $W$ unchanged or replaces it by $W^{-1}$, preserving the field.
\end{remark}

\begin{remark}[Why case 2 is separate]\label{res:1.4} Renumber at the start of the all-large tail. Here $B_n=B_0$ and $t_n\to S>0$ by~\cite[Proposition 2.3]{Landen}. Passing to the limit in the integral gives $B_0=\operatorname{arsinh}S$. With $Z=e^{-2B_0}$ we obtain
\[
\nu_*=(1+S^2)^{-1}=\operatorname{sech}^2 B_0
=\frac{4Z}{(1+Z)^2},\qquad K(\nu_*)=K(Z+Z^{-1}).
\]
If $Z$ is transcendental, inversion is a nontrivial automorphism fixing this subfield, and $Z$ satisfies a quadratic over it. Thus the index is exactly two. Moreover $e^{B_0}$ has degree four over $K(\nu_*)$, since $Z$ is not a square in $K(Z)$ by its odd order at zero.
\end{remark}

In cases 2 and 3 the lower bounds in \eqref{eq:3} use only the current state with a periodic controller. In particular, rational expressions in a bounded window containing several root extractions yield no additional limits. The classification allows arbitrary fixed finite expression sizes. It imposes no convergence rate.

\subsection*{Prior work and scope}

The descent in \eqref{eq:1} is classical~\cite{DLMF}. The two-root parametrization, affine transport \eqref{eq:2}, moving endpoint estimates and a quadratically convergent periodic output are given in~\cite{Landen}. For a periodic word containing a small step, the limit in~\cite[Theorem 5.2]{Landen} is $X=\exp(-P D_0)=W^{P/(2b)}$, with $P$ divisible by six and by $b$. Since $b$ is odd, the exponent is an integer. The choice of generator matters for rational observations. The problem here is to classify all limits, including those obtained by cancelling several leading terms.

Cremona and Thongjunthug~\cite{Cremona} study choices of square roots in the complex arithmetic-geometric mean and their relation to period lattices. Karp and Sitnik~\cite{Karp} give convergent expansions for the first incomplete elliptic integral near a logarithmic singularity. We work directly with the real recurrence. Our local series is obtained from the one-step defect in~\cite[(13)]{Landen}, and its coefficient field is used to distinguish the three operations in \eqref{eq:3}. Appendix~\ref{app:A} gives an explicit theta-function formula for this series.

Huang and Kauers~\cite[Theorem 8]{Huang} characterize limits of coefficient sequences of algebraic generating functions over a real field as the real elements algebraic over that field. Here we fix one orbit and vary the operations used to observe it. Kato~\cite[Theorem 2.1]{Dimension} studies the minimum state dimension for reproducing a scalar analytic orbit, and~\cite{Costs} studies square-root depth in that setting. Our square-root expressions have no prescribed depth bound. Section~\ref{sec:5} adapts the diagonal argument of~\cite{Dimension} to convergent outputs without a scalar germ.

\section{Words without a periodic tail}\label{sec:2}

Put $y_n=B_n/L_n$. Then $y_{n+1}$ is $y_n/2$ or $1-y_n/2$. Both satisfy $T(y_{n+1})=y_n$ with $T(u)=2\min(u,1-u)$.

\begin{lemma}\label{res:2.1}
The accumulation set of $(y_n)$ is finite if and only if the word is eventually periodic.
\end{lemma}

\begin{proof} A periodic tail acts at each complete period by a strict affine contraction. Conversely, the accumulation set $E$ is compact and nonempty. Continuity gives $T(E)\subseteq E$. If $y_{n_j}\to e$, compactness gives a subsequence of $y_{n_j+1}$ converging to some $e'\in E$ with $T(e')=e$. If $E$ is finite then $T$ permutes it. For large $n$ the nearest point $e_n\in E$ is unique and $|y_n-e_n|\to0$. Since $T(e_{n+1})-e_n\to0$, finiteness gives equality to zero eventually. Thus $e_{n+1}=(T|_E)^{-1}(e_n)$ eventually, so this sequence is eventually periodic. The point $1/2$ maps to one and then zero, so cannot lie on a cycle. Eventually $e_{n+1}$ and $y_{n+1}$ lie on the same side of $1/2$. That side determines $\epsilon_n$.
\end{proof}

\begin{proposition}\label{res:2.2}
In case 1 every finite semialgebraic observation limit belongs to $K$.
\end{proposition}

\begin{proof} Take the earliest state in each window as input. The finitely many possible intervening words define semialgebraic maps over $K$. By composition and quantifier elimination~\cite{BCR}, we have a finite family of partial semialgebraic observations of a single state.

Each graph lies in the zero set of a nonzero polynomial over $K$. Indeed, take a quantifier-free description and discard identically zero polynomials. If none of the remaining polynomials vanished at a graph point, the signs would be constant in a neighborhood, contradicting single-valuedness. Multiply over the finite family to obtain a common relation
\begin{equation}\label{eq:6}
\sum_{(i,j)\in S} k^i\nu^j P_{ij}(Y)=0,\qquad 0\ne P_{ij}\in K[Y].
\end{equation}
Choose an accumulation point $u\in(0,1)$ avoiding all ties among the finitely many weights $i+2uj$. This is possible by Lemma~\ref{res:2.1}. Along a subsequence tending to that phase,~\cite[Lemma 3.1]{Landen} gives
\begin{equation}\label{eq:7}
L=\log(4/k)+o(1),\qquad B=\tfrac12\log(4/\nu)+o(1).
\end{equation}
Thus $\log\nu/\log k\to2u$. Divide \eqref{eq:6} by the unique monomial of least weight. Every other monomial ratio tends to zero, and all $P_{ij}(Y)$ stay bounded because $Y$ converges. A finite full limit must be a root of the surviving polynomial.
\end{proof}

Together with constant observations this proves case 1 of Theorem~\ref{res:1.2}.

\section{Analytic curves for the periodic states}\label{sec:3}

Start at a periodic tail with at least one small step. By contraction, \eqref{eq:4} has a unique periodic solution. No phase is zero since every cyclic period sends zero to a positive number. No phase is one since this would require a preceding zero. Each phase is fixed by a map $y\mapsto(A_0\pm y)/2^m$ for an integer $A_0$ and period $m$, so its reduced denominator is odd. From a reduced $a/b$ the next phase is $a/(2b)$ or $(2b-a)/(2b)$. Reduction must cancel exactly two since the new denominator is odd and $\gcd(a,b)=1$. This proves the common denominator assertion and shows that every reduced numerator is even.

Let $\sigma_0=1,\ \sigma_{n+1}=\epsilon_n\sigma_n$. By \eqref{eq:2},
\begin{equation}\label{eq:8}
B_n-\theta_n L_n=\sigma_n D_0 .
\end{equation}
Fixing the index modulo $2m$ fixes both phase and sign. Equations \eqref{eq:7}--\eqref{eq:8} hold along each such class as $L_n\to\infty$. In particular $\nu_n$ and $k_n^2/\nu_n$ both tend to zero.

\begin{lemma}[Analytic defect]\label{res:3.1}
Set $v=\nu,\ w=k^2/\nu$ and $d=\tfrac12\log(4/v)-\theta\log(4/k)$. For each position of the periodic word there exists a real analytic germ $E(v,w)$ at zero, with rational Taylor coefficients and zero constant term, such that at all sufficiently late visits to that position
\begin{equation}\label{eq:9}
d-\sigma D_0=E(v,w).
\end{equation}
\end{lemma}

\begin{proof} Put $g(s)=(1+\sqrt{1-s})^{-2}$ and $h=vw\,g(vw)$. Then \eqref{eq:1} gives
\begin{equation}\label{eq:10}
A=v\,U(v,w),\quad
U=(1+h)^2(1+\sqrt{1-w})^2/4,\qquad
C=vw^2g(vw)^2/U.
\end{equation}
Indeed $4h=v w(1+h)^2$ and $A>h$. The next $(v,w)$ is $(A,C)$ or $(C,A)$ because $AC=h^2$. These are analytic germs with rational coefficients. At zero, their linear parts send $(v,w)$ respectively to $(v,0)$ and $(0,v)$.

For the position $i$ write $c=\log(1+h/A)$, $\lambda=\log(1+h)$. The quotient $h/A=w g(vw)/U$ is analytic at zero and vanishes there. With $d'$ at the next position, the identity~\cite[(13)]{Landen} is
\begin{equation}\label{eq:11}
d-\epsilon_i d'=-c+(1-\theta_i)\lambda=:e_i(v,w).
\end{equation}
It also follows by using $\log(4/k)=\tfrac12\log(4/h)+\lambda$ and $\tfrac12\log(4/v)=\tfrac12\log(4/A)-c+\lambda$ in the definition of $d$.

Use a block of length $2m$ starting at position $i$. The product of signs is one. The state map $S_i$ of the block has zero differential at zero, since a small step followed by either step kills the linear part, and one small step occurs in the first $m$ positions. Summing \eqref{eq:11} with successive sign products gives $d_n-d_{n+2m}=J_i(v_n,w_n)$, where $J_i$ is analytic over $\mathbb Q$ and vanishes at zero. Define
\[
E_i=\sum_{\ell\ge0} J_i\circ S_i^{\circ\ell}.
\]
On a sufficiently small complex ball the norm of $S_i(z)$ is at most $\|z\|/2$ and $J_i(z)=O(\|z\|)$. The series converges normally there. Its summands have order at least $2^\ell$, so every coefficient is a finite sum of rational numbers. Telescoping and \eqref{eq:7}--\eqref{eq:8} give \eqref{eq:9}.
\end{proof}

\begin{proposition}[Coefficient field of a whole window]\label{res:3.2}
For a fixed class modulo $2m$, all sufficiently late states in that class, together with any fixed number of successors, lie on an analytic curve germ parametrized near zero with coefficients in $\mathbb Q(W)$. The parameters of the actual visits are positive and tend to zero. Conversely, let $F'\subseteq\mathbb C$ be a field and let a one-parameter analytic germ at zero in the first-state coordinates $(k,\nu)$ have all its Taylor coefficients in $F'$. If its values at parameters tending to zero include infinitely many distinct visits in this class, then $\mathbb Q(W)\subseteq F'$. Thus the least coefficient field is the same for every class, although the parametrizations may differ.
\end{proposition}

\begin{proof} Fix $\theta=a/b$ and the sign $\sigma$. Since $b$ is odd and $\gcd(a,b)=1$, we have $\gcd(b,2a)=1$. Choose integers $l,j$ with $bl+2aj=1$. For positive coordinates set
\begin{equation}\label{eq:12}
r=k^l\nu^j,\qquad V=\nu^b/k^{2a},\qquad
k=r^b V^{-j},\quad \nu=r^{2a} V^l,\quad
w=r^{2b-2a}V^{-2j-l}.
\end{equation}
The inverse formulas follow by multiplication. Equation \eqref{eq:9} gives
\begin{equation}\label{eq:13}
V=4^{b-2a}W^\sigma\exp(-2b E_i(\nu,w)).
\end{equation}
In particular $V\to V_0=4^{b-2a}W^\sigma>0$ and $r^b=k V^j\to0$. Substitute \eqref{eq:12} into the right side of \eqref{eq:13}. Both exponents $2a$ and $2b-2a$ are positive. Even negative powers of $V$ are analytic near $V_0$. At $r=0$ the right side is constant as a function of $V$, so the derivative of the left side minus the right side in $V$ is one. The analytic implicit function theorem gives a unique branch $V(r)$ through $V_0$. To track the field, write $V=V_0+\Delta$ and $F_0=\mathbb Q(W)$. The right side of \eqref{eq:13} belongs to
\[
V_0+r^{2\min(a,b-a)}F_0[[r,\Delta]].
\]
Indeed, integer powers of $V_0+\Delta$ expand over $F_0$ since $V_0\ne0$, and the argument of the exponential has positive order in $r$ by Lemma~\ref{res:3.1}. Thus for every $N\ge1$ the coefficient of $r^N$ on the right involves only coefficients of $\Delta(r)$ of orders less than $N$. Induction gives $V(r)\in F_0[[r]]$ without any transcendence assumption on $W$. The actual states lie on the branch by uniqueness.

Now \eqref{eq:12} gives $k,\nu,w$ over the same field. Formula \eqref{eq:10} and $h=vw g(vw)$ give each successive state over that field, with the positive square roots expanded at one. This proves sufficiency for the entire window.

For necessity, only the first state in each window is needed. Let $n_q\to\infty$ run through visits in the fixed class, and let $\tau_q\to0$ satisfy
\[
(k(\tau_q),\nu(\tau_q))=(k_{n_q},\nu_{n_q}).
\]
Both coordinates vanish at zero by continuity, and neither is the zero germ because both are positive at the visits. Hence there are positive integers $\alpha,\beta$ and nonzero $c_k,c_\nu\in F'$ such that
\[
k(\tau)=\tau^\alpha(c_k+O(\tau)),\qquad
\nu(\tau)=\tau^\beta(c_\nu+O(\tau)).
\]
Along the visits,
\[
\frac{\nu(\tau_q)^b}{k(\tau_q)^{2a}}
=\tau_q^{b\beta-2a\alpha}
\left(\frac{c_\nu^b}{c_k^{2a}}+o(1)\right)
\longrightarrow 4^{b-2a}W^\sigma
\]
by \eqref{eq:13}. Taking absolute values forces $b\beta=2a\alpha$, since the limit is finite and nonzero. Returning to the original quotient gives
\[
W^\sigma=4^{2a-b}\frac{c_\nu^b}{c_k^{2a}}\in F'.
\]
As $\sigma=\pm1$, this yields $W\in F'$ in every class. The argument allows complex parameters and requires no regularity of the parametrization beyond analyticity at zero.
\end{proof}

Appendix~\ref{app:A} gives a second construction using explicit series. The lower bound on the coefficient field applies to either construction.

\begin{proposition}[A tail of large steps]\label{res:3.3}
In case 2 the analogous parametrization holds over $\mathbb Q(\nu_*)$ with parameter $k$. The least coefficient field in the sense of Proposition~\ref{res:3.2} is $\mathbb Q(\nu_*)$.
\end{proposition}

\begin{proof} By~\cite[Proposition 2.3]{Landen}, the endpoint $t_n$ tends to a finite $S>0$, hence $\nu_*=(1+S^2)^{-1}\in(0,1)$. Near $(0,\nu_*)$ the large-step map is analytic by \eqref{eq:10}, with $w=k^2/\nu$. It has the form
\[
(k,\nu)\longmapsto(h(k),\nu+k^2 \Psi(k,\nu)).
\]
Here the Taylor coefficients at $(0,\nu_*)$ belong to $\mathbb Q(\nu_*)$. To see that the same is true of the terminal second coordinate, choose a small complex disc about $\nu_*$ avoiding zero and a small disc in $k$ where $|h(k)|\le |k|/2$. The analytic $\Psi$ is bounded by some $C_1$ on a smaller closed product. Start in the inner half of the second-coordinate disc and shrink the $k$ radius so that $C_1\sum_{n\ge0}|k|^2 4^{-n}$ is less than the remaining margin. All iterates stay in the product. The second coordinates converge normally to an analytic function $\nu_\infty(k,\nu)$ with $\nu_\infty(0,\nu)=\nu$. The $n$th increment has order at least $2^{n+1}$ in $k$, so each Taylor coefficient comes from finitely many increments.

Every sufficiently late state satisfies $\nu_\infty(k,\nu)=\nu_*$. The derivative in $\nu$ at $(0,\nu_*)$ is one. The unique implicit branch over $\mathbb Q(\nu_*)$ and its finitely many successors give the required parametrization. Conversely, in any competing germ the constant term of the second coordinate of the first state is $\nu_*$ by continuity. Thus every coefficient field contains $\mathbb Q(\nu_*)$.
\end{proof}

\section{Classification of limits}\label{sec:4}

\begin{lemma}[Evaluation along an analytic curve]\label{res:4.1}
Let $F\subseteq\mathbb R$ be a field containing $K$. Suppose all coordinates of a curve are convergent power series at zero with coefficients in $F$. Consider a sequence of positive parameters tending to zero on which a fixed observation over $K$ is defined and has a finite limit. The limit belongs to $F$, $F^{(2)}$ or $F^{\rm ra}$ according as the observation is rational, uses arithmetic and square roots, or is semialgebraic.
\end{lemma}

\begin{proof} For a rational expression, a denominator nonzero on the sequence is not the zero germ. The quotient has a convergent Laurent expansion, and a finite limit precludes a pole.

For arithmetic and square roots, induct on the expression. Each intermediate result has a convergent Laurent series in a variable $r^{1/2^a}$ with coefficients in a finite real quadratic tower. For addition and multiplication pass to a common tower and a common exponent denominator. Invert a nonzero germ by extracting its first nonzero term. For a square root the zero germ is immediate. Otherwise the leading coefficient must be positive by the real evaluations on the sequence. Factor the leading monomial and expand the remaining unit about one. This requires at most one more square root of a coefficient and a doubling of the exponent denominator. Thus a finite limit lies in $F^{(2)}$.

For a partial semialgebraic function, substitute the curve into a quantifier-free formula for its graph. The sign tests now involve polynomials in the output $Y$ with analytic coefficients in $F[[r]]$. Discard tests which become identically zero, replacing them by their truth values. At every observation point at least one polynomial which is nonzero as a polynomial in $Y$ at that parameter must vanish at the output. Otherwise the truth value would be constant on an interval of $Y$, contradicting uniqueness. Pass to a subsequence with the same such polynomial. Divide by the least order in $r$ among its nonzero coefficients and let $r$ tend to zero. The resulting polynomial in $F[Y]$ is nonzero and vanishes at the limit. This argument permits the entire curve to lie in an exceptional algebraic locus.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{res:1.2}] Case 1 follows from Proposition~\ref{res:2.2} and constants. For the upper bounds in the other cases fix, along an infinite subsequence, the phase and sign of the earliest state in the window and the formula used. Apply Proposition~\ref{res:3.2} or~\ref{res:3.3} and Lemma~\ref{res:4.1}, extending the coefficient field from $\mathbb Q(\omega)$ to $F=K(\omega)$ for the respective generator. The whole window is parametrized before applying the observation.

For the lower bounds, $\nu_n$ itself tends to $\nu_*$ in case 2. In case 3 put $a_n=b\theta_n$. Equations \eqref{eq:12}--\eqref{eq:13} imply
\begin{equation}\label{eq:14}
\left(\frac{\nu_n^b}{4^{b-2a_n}k_n^{2a_n}}\right)^{\sigma_n}\longrightarrow W .
\end{equation}
The formula is rational at each of the finitely many phases. Thus in either case there is a sequence of allowed rational observations converging to a generator $\omega$ of $F=K(\omega)$.

Every element of $F$ can now be obtained by a rational function whose denominator does not vanish at $\omega$. To realize a finite tower, replace a square root of an exactly zero target radicand by zero. Every remaining radicand has positive limit, and every divisor has nonzero limit. This proves the lower bound for $F^{(2)}$.

Finally let $\xi$ be real algebraic over $F$. Take its minimal polynomial over $F$, express the coefficients as rational functions of $\omega$ and clear denominators nonzero at $\omega$. The resulting $P\in K[U,Y]$ satisfies $P(\omega,\xi)=0$ and $\partial_Y P(\omega,\xi)\ne0$ by separability. Choose rational endpoints isolating $\xi$ in a small interval on which the derivative has constant nonzero sign at $U=\omega$. The endpoint signs persist for $U$ near $\omega$, as does strict monotonicity on the closed interval. Selecting the unique root in that interval defines a partial semialgebraic function over $K$ and its values tend to $\xi$. This proves \eqref{eq:3}.
\end{proof}

\begin{corollary}\label{res:4.2}
If the generator $\omega$ is transcendental, then
\[
F\subsetneq F^{(2)}\subsetneq F^{\rm ra}.
\]
If it is algebraic, all three fields equal $K$.
\end{corollary}

\begin{proof} In the first case $\omega>0$ is an indeterminate over $K$ in the field-theoretic sense. Eisenstein's criterion at $U$ for $Y^2-U$ and $Y^3-U$ gives degrees two and three. Thus $\sqrt\omega\notin F$ and $\sqrt[3]\omega$ cannot belong to a tower of degrees dividing a power of two. The second case follows from real closedness of $K$.
\end{proof}

\section{A logarithmic obstruction and a state bound}\label{sec:5}

\begin{corollary}\label{res:5.1}
For $k_0=\nu_0=1/\sqrt2$ with only small steps the rational limit field is $K(e^{\pi/2})$. The number $e^{\pi/4}$ needs a square root beyond rational observations and $e^{\pi/6}$ needs more than arithmetic and square roots. No finite semialgebraic observation in Definition~\ref{res:1.1} converges to $\pi/2$.
\end{corollary}

\begin{proof} Here $\theta=2/3$ and $b=3$. The modulus equals its complementary modulus, so $L_0=\pi/2$. The endpoint $t_0=1/\sqrt{k_0}$ is fixed by $t\mapsto1/(k_0t)$, which interchanges the two parts of the complete integral~\cite[(6)]{Landen}. Hence $B_0=L_0/2=\pi/4$ and $W=\exp(4L_0-6B_0)=e^{\pi/2}$. Nesterenko~\cite{Nesterenko} proves algebraic independence of $\pi$ and $e^\pi$. Hence $W$ is transcendental and $\pi$ is transcendental over $K(W)$. Apply Theorem~\ref{res:1.2} and Corollary~\ref{res:4.2}.
\end{proof}

The obstruction concerns the prescribed observation model. A separate continuously updated real coordinate is outside this model. The independence used above does not decide whether $e$ is algebraic over $K(e^{\pi/2})$.

\subsection*{Autonomous realizations}

A $\kappa$-coordinate realization over $K$ consists of $s_0\in K^\kappa$ and fixed partial semialgebraic maps $R,H$ over $K$ with $s_{n+1}=R(s_n)$ and output $H(s_n)$ defined for every $n\ge0$. Reproducing a sequence means equality at every index. Generating a number requires only convergence to it. We count stored real coordinates between steps. There is no external controller or access to the index, and $H$ need not extend to the limiting state. A sequence $Y_n\to X$ has exact quadratic convergence if $Y_n\ne X$ eventually and
\[
0<\lim_{n\to\infty}\frac{|Y_{n+1}-X|}{|Y_n-X|^2}<\infty.
\]

For a periodic word of length $m$ containing a small step, choose a positive multiple $P$ of six with $b\mid P$. Set $\delta=2\min_{0\le i<m}\min(\theta_i,1-\theta_i)$ and choose an integer $J\ge1$ with $2^J\delta>2$. In our notation~\cite[(11)]{Landen} reads
\begin{equation}\label{eq:15}
\begin{aligned}
Q_n&=(4/\nu_n)^{-P/2}(4/k_n)^{P\theta_n}
(1+h_n)^{P(2/3-\theta_n)}\\
&\quad\times\prod_{\ell=0}^{J-1}
(1+h_{n+\ell}/A_{n+\ell})^{-P\sigma_n\sigma_{n+\ell}},\qquad
Y_n=Q_n^{\sigma_n}.
\end{aligned}
\end{equation}
Here $h_i,A_i$ are computed by \eqref{eq:1} even when the small root is used. All exponents are integers. Relative to $1-\theta_n$ in \eqref{eq:11}, the choice $2/3-\theta_n$ contributes $-(P\sigma_n/3)\log(1+h_n)$ to $\log Y_n$, retaining the leading term $-P\sigma_n k_n^2/12$ in the logarithmic error~\cite[(12)]{Landen}. The implementation in~\cite[\S\,5]{Landen} uses a finite controller or a rotating vector of length $2m$. The same section excludes a scalar $C^2$ germ generating the output tail, since the signed quadratic error quotient has two distinct accumulation points. That argument alone does not address a hidden scalar state with a separate observation. The following construction encodes the controller in the two vanishing coordinates, and the lower bound uses no germ assumption.

\begin{proposition}[Two convergent coordinates]\label{res:5.2}
For an algebraic initial pair, \eqref{eq:15} admits an autonomous realization over $K$ with two coordinates tending to zero, using only arithmetic and square roots. If $X=\exp(-PD_0)$ is transcendental, two coordinates are minimal even for generating $X$ by semialgebraic maps over $K$ in this model. In particular the minimum for generating $e^{\pi/2}$ with exact quadratic convergence is two.
\end{proposition}

\begin{proof} Encode $i=n\bmod 2m$ by $(k,z)=(k,k(2i+\nu))$. The initial state is $(k_0,k_0\nu_0)\in K^2$. Then $u=z/k$ lies strictly between $2i$ and $2i+1$. Set $I_0=1$, $I_{2m}=0$ and
\[
I_j=\frac12\left(1+\frac{u-2j}{\sqrt{(u-2j)^2}}\right)
\qquad(1\le j<2m).
\]
The differences $I_j-I_{j+1}$ select the current index, and $\nu=u-2\sum_{j=1}^{2m-1} I_j$. For each candidate $j$, compute \eqref{eq:15} on a temporary copy starting at the decoded pair with phase and sign indexed by $j$. Compute the next state as $(h,h(2i'+\nu'))$ with $i'=(j+1)\bmod 2m$ and $\nu'$ the root prescribed at $j$. All candidates are defined on $\mathcal D$ by~\cite[Lemma 2.2]{Landen}. Weighting each by $I_j-I_{j+1}$ and summing gives fixed formulas for both maps. Since $0<z<4mk$, both coordinates vanish.

Lemma~\ref{res:5.3} below excludes one coordinate when $X$ is transcendental. A system with no stored coordinates gives a constant in $K$. Conversely, for $X\in K$ the constant output $X$ suffices for generation alone.

By~\cite[Theorem 5.2, (12)]{Landen}, $Y_n\to X$ and
\[
\lim_{n\to\infty}\frac{|Y_{n+1}-X|}{|Y_n-X|^2}=\frac{3}{4PX}.
\]
For Corollary~\ref{res:5.1} take $m=1$, $P=6$, $J=2$. Then $X=e^{\pi/2}$ is transcendental and the constant is $1/(8X)$.
\end{proof}

\begin{lemma}[Scalar output limits]\label{res:5.3}
Let $R,H$ be scalar partial semialgebraic maps over $K$. Suppose $s_0\in\mathbb R$, all $y_n=H(R^{\circ n}(s_0))$ are defined and $y_n\to\xi$. If the output is not eventually constant or if $s_0\in K$, then $\xi\in K$.
\end{lemma}

\begin{proof} Suppose first that the output is not eventually constant. The image of $(H,H\circ R)$ on its common domain has semialgebraic dimension at most one~\cite[\S\,2.8]{BCR}, hence empty interior. Quantifier elimination and the sign argument of Proposition~\ref{res:2.2} give a nonzero polynomial in $K[T_0,T_1]$ vanishing on all consecutive pairs. Remove all factors $T_1-T_0$, leaving $G$. Infinitely many pairs are unequal, so along those pairs $G(y_n,y_{n+1})=0$. Thus $G(\xi,\xi)=0$, while $G(T,T)$ is nonzero by the factor theorem. This proves $\xi\in K$ even for an arbitrary real initial state. In the eventually constant case, $s_0\in K$ ensures every output lies in $K$, since single-valued semialgebraic maps over a real closed field preserve its points. Thus $\xi\in K$ in both cases.
\end{proof}

\section{Further questions}\label{sec:6}

The lower constructions can depend on the orbit, for instance through a rational isolating interval. A uniform choice for a varying family of orbits would impose additional restrictions. Another question is how the classification changes if one adds a single continuously updated accumulator or allows windows of growing length. The present classification also leaves open the cost of attaining a prescribed convergence order within a given field.

\appendix
\section{An explicit parametrization by theta functions}\label{app:A}

The parametrization below proves the existence assertion of Proposition~\ref{res:3.2} independently of Lemma~\ref{res:3.1}. The final paragraph identifies the resulting defect germ with the series in that lemma. For background on theta functions and elliptic Landen transformations see Manna and Moll~\cite[\S\,7.1]{Manna}. Put $k'=\sqrt{1-k^2}$, $u=B/M(k)$ and
\[
x=e^{-2B},\qquad y=e^{-2(L-B)},\qquad q=xy=e^{-2L}.
\]
The nome is $q$ by the definition of $L$. Equation \eqref{eq:2} sends $(x,y)$ to $(x,xy^2)$ on a large step and to $(xy^2,x)$ on a small step.

Substituting $t=\tan\phi$ in the endpoint integral gives $\phi=\operatorname{am}(u,k')$ at the upper endpoint. Hence
\[
\nu=\frac{1+k^2\tan^2\phi}{1+\tan^2\phi}=\operatorname{dn}^2(u,k').
\]
Since $0<u<\mathbf K(k')$, the positive root is $\operatorname{dn}(u,k')$. Jacobi's imaginary transformation and the reciprocal of the formula for $\operatorname{cd}$~\cite[Table 22.6.1 and (22.2.8)]{DLMF} give, with $\zeta=\pi\mathrm i u/(2\mathbf K(k))=\mathrm i B$,
\[
\sqrt\nu=\operatorname{dc}(\mathrm i u,k)=
\frac{\vartheta_2(0,q)}{\vartheta_3(0,q)}
\frac{\vartheta_3(\mathrm i B,q)}{\vartheta_2(\mathrm i B,q)}.
\]

Define
\[
\begin{aligned}
f(q)&=\sum_{j\ge0}q^{j(j+1)},&
g_0(q)&=1+2\sum_{j\ge1}q^{j^2},\\
N(x,y)&=1+\sum_{j\ge1}y^{j^2}(x^{j^2-j}+x^{j^2+j}),&
G_0(x,y)&=\sum_{j\ge0}y^{j^2+j}(x^{j^2}+x^{(j+1)^2}).
\end{aligned}
\]
In the Fourier series~\cite[(20.2.2)--(20.2.3)]{DLMF}, use
\[
2\cos(2j\mathrm i B)=x^j+x^{-j},\qquad
2\cos((2j+1)\mathrm i B)=x^{-1/2}(x^{j+1}+x^{-j}).
\]
Substitution of $q=xy$ gives $\vartheta_2(0,q)=2q^{1/4}f(q)$, $\vartheta_3(0,q)=g_0(q)$, $\vartheta_3(\mathrm i B,q)=N(x,y)$ and $\vartheta_2(\mathrm i B,q)=q^{1/4}x^{-1/2}G_0(x,y)$. Consequently
\[
\nu=\Phi(x,y)=4x\left(\frac{f(q)N(x,y)}{g_0(q)G_0(x,y)}\right)^2,
\qquad k=4\sqrt{xy}\left(\frac{f(q)}{g_0(q)}\right)^2
\]
by~\cite[(22.2.2)]{DLMF}. The four series converge normally near the origin and have constant term one, so $\Phi\in\mathbb Z[[x,y]]$. Replacing $B$ by $L-B$ sends the endpoint $t$ to $1/(kt)$ and $\nu$ to $k^2/\nu$ by~\cite[(6)]{Landen}. Thus $w=\Phi(y,x)$.

For fixed $\theta=a/b$ and $\sigma$, \eqref{eq:8} becomes $x^{b-a}y^{-a}=W^\sigma$. Take the same integers $l,j$ as in \eqref{eq:12}, so $bl+2aj=1$. Put $\eta=\sqrt{xy}>0$ and $s=\eta^l x^j$. The two monomial relations invert exactly as in \eqref{eq:12}:
\[
W^\sigma=x^b\eta^{-2a},\qquad
\eta=s^bW^{-\sigma j},\qquad
x=s^{2a}W^{\sigma l},\qquad
y=s^{2(b-a)}W^{-\sigma(2j+l)}.
\]
Since $s^b=\eta W^{\sigma j}$ and $L\to\infty$, the visit parameters tend to zero. All exponents of $W$ are integers. In particular, the expression for $\eta$ supplies the analytic extension from $s>0$ without adjoining a square root of $W$. The formulas for $k$ and $\nu$ therefore have Taylor coefficients in $\mathbb Q(W)$. Each step updates $x,y$ by monomials and sends $\eta$ to $\eta^2$, proving the same assertion for all fixed windows. The leading-coefficient argument in Proposition~\ref{res:3.2} gives minimality here as well.

\noindent\textbf{Identification of the defect germ.} Subtracting $B-\theta L$ from $d$ gives
\[
\widetilde E_i=\tfrac12\log(4x/\nu)-\tfrac\theta2\log(16xy/(\nu w)).
\]
Both arguments of the logarithms are analytic units with value one at the origin. The map $(x,y)\mapsto(\nu,w)$ has derivative $4I_2$ at zero, so its analytic inverse has rational Taylor coefficients. Thus $\widetilde E_i$ is an analytic germ in $(\nu,w)$ vanishing at zero. To identify it as a germ, use the step map $\Theta_i$ of \eqref{eq:10}. By \eqref{eq:2}, \eqref{eq:4} and \eqref{eq:11},
\[
\widetilde E_i-\epsilon_i\widetilde E_{i+1}\circ \Theta_i=e_i
\]
on the small positive quadrant and hence as analytic germs. Summing over the block of Lemma~\ref{res:3.1} gives $\widetilde E_i=J_i+\widetilde E_i\circ S_i$. Iterating and using $S_i^{\circ n}\to0$ gives exactly the series for $E_i$.

\section*{AI disclosure}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to develop and check the proofs, investigate prior work, draft and revise this manuscript, and prepare and check the \LaTeX{} source and PDF. Its contributions included the phase argument, the analytic defect series, the classification by allowed operations, the two-coordinate encoding and verification of the theta parametrization and coefficient field. Anthropic Claude Opus 5.6 provided AI review of successive drafts and suggested clarifications to the realization model, related references, the field comparison for large steps and the theta-function approach in Appendix~\ref{app:A}.


\clearpage
\begin{thebibliography}{10}
\bibitem{Landen}
E. Kato, \href{https://hexagonmath.org/2701.02416}{Quadratic recovery of exponential limits from a singular Landen iteration}, Hexagon 2701.02416 (2027).

\bibitem{DLMF}
NIST Digital Library of Mathematical Functions, \href{https://dlmf.nist.gov/19.8}{\S\,19.8} (19.8.11)--(19.8.15), \href{https://dlmf.nist.gov/20.2}{\S\,20.2}, \href{https://dlmf.nist.gov/22.2}{\S\,22.2} and \href{https://dlmf.nist.gov/22.6}{\S\,22.6}.

\bibitem{Cremona}
J. E. Cremona and T. Thongjunthug, \href{https://arxiv.org/abs/1011.0914v3}{The complex AGM, periods of elliptic curves over $\mathbb C$ and complex elliptic logarithms}, \href{https://doi.org/10.1016/j.jnt.2013.02.002}{Journal of Number Theory \textbf{133} (2013), 2813--2841}, arXiv:1011.0914v3, \S\,2.

\bibitem{Karp}
D. Karp and S. M. Sitnik, \href{https://doi.org/10.1016/j.cam.2006.04.053}{Asymptotic approximations for the first incomplete elliptic integral near logarithmic singularity}, Journal of Computational and Applied Mathematics \textbf{205} (2007), 186--206, \href{https://arxiv.org/abs/math/0604026}{arXiv:math/0604026}.

\bibitem{Huang}
H. Huang and M. Kauers, D-finite Numbers, International Journal of Number Theory \textbf{14} (2018), no. 7, 1827--1848, \href{https://arxiv.org/abs/1611.05901v3}{arXiv:1611.05901v3}, \href{https://doi.org/10.1142/S1793042118501099}{doi:10.1142/S1793042118501099}.

\bibitem{Dimension}
E. Kato, \href{https://hexagonmath.org/2701.00740}{Local Convergence and Minimal Semialgebraic Realizations of Analytic Orbits}, Hexagon 2701.00740 (2027).

\bibitem{Costs}
E. Kato, \href{https://hexagonmath.org/2701.01738}{Initial Algebraic Information, State Dimension and Square-Root Depth in Analytic Iteration}, Hexagon 2701.01738 (2027).

\bibitem{BCR}
J. Bochnak, M. Coste and M.-F. Roy, \href{https://doi.org/10.1007/978-3-662-03718-8}{Real Algebraic Geometry}, Springer, 1998, \S\S\,2.2, 2.8.

\bibitem{Nesterenko}
Yu. V. Nesterenko, \href{https://www.mathnet.ru/eng/sm158}{Modular functions and transcendence questions}, Sbornik: Mathematics \textbf{187}, no. 9 (1996), \href{https://doi.org/10.1070/SM1996v187n09ABEH000158}{1319--1348}.

\bibitem{Manna}
D. V. Manna and V. H. Moll, \href{https://doi.org/10.1017/9781009701242.014}{Landen Survey}, in \emph{Probability, Geometry and Integrable Systems}, M. Pinsky and B. Birnir (eds.), MSRI Publications \textbf{55}, Cambridge University Press (2008), 287--320. See \href{https://arxiv.org/abs/0707.2500v1}{arXiv:0707.2500v1}, \S\,7.1.

\end{thebibliography}
\end{document}